\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{enumitem}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\title{Fixed Composition Testers\\for Strong Positivity}
\author{Robert Barritz\\\small Independent researcher}
\date{September 14, 2026\\\small Preprint, version 1.0 (first public release)}
\hypersetup{pdftitle={Fixed Composition Testers for Strong Positivity},pdfauthor={Robert Barritz},pdfsubject={Finite Hermitian matrices, decoherence functionals and tensor composition},pdfkeywords={strong positivity, decoherence functional, tensor composition, positive semidefinite matrix, Gaussian integers}}
\begin{document}
\maketitle
\begin{abstract}
For a finite Hermitian matrix, positivity on event indicators is weaker
than positive semidefiniteness. We characterize the fixed finite positive
semidefinite partners whose tensor powers close this gap: a partner is
universal exactly when it has a non-real entry in the history basis.
The tested matrix occurs only once. A Gaussian-integer construction
establishes the quadrature case, and disjoint event selectors extend it
to arbitrary non-real partners, including mixed partners. A direct
four-phase averaging proof gives an explicit finite-copy bound in terms
of a negative spectral gap and a non-real principal block of the partner.
For a normalized noisy two-history family, an all-event lower bound and
an explicit upper event yield the sharp weak-imaginary asymptotic
$N_*\sim\eta^{-1}\operatorname{arcosh}(1/\delta)$, uniformly over relative
negative gaps $0<\delta\le1/2$. This proves the joint order
$\eta^{-1}\log(1/\delta)$ necessary as well as sufficient. Pure partners
approaching a real phase admit a sharper bound by tensor blocking.
For the quadrature tester, finite-depth positivity certifies spectral
proximity at the optimal rate $4^{-r}$. We also give event-tolerance
bounds, a conditional finite-composition CHSH certificate, a quantum
projector-history realization, and an obstruction to any exact universal
test using finitely many finite partners. The results concern matrix
composition and full event algebras; they do not assert experimental
access to arbitrary events or derive a physical probability law.
\end{abstract}
\textbf{Keywords:} decoherence functionals; strong positivity; tensor
composition; non-real matrices; copy cost; spectral bounds; event indicators.

\section{Introduction and relation to existing work}
In a finite history description, a Hermitian matrix $D$ assigns an event $A$
the weight $\one_A^*D\one_A$. Requiring all such weights to be nonnegative
tests only zero-one vectors. Requiring $D$ to be positive semidefinite tests
all complex vectors. The second condition is usually called \emph{strong
positivity} in the literature on decoherence functionals.

The role of composition in motivating strong positivity is established.
Bo\"es and Navascu\'es prove that the strongly positive class cannot be
enlarged while retaining tensor closure; their Lemma 3 constructs a quantum
partner adapted to a negative direction of the matrix being tested
\cite{boes}. They also discuss the nonnegative-entry class, which contains
matrices that are not positive semidefinite. Dowker and Wilkes formalize
the positive-entry class and analyze its Galois dual and self-composition
\cite{dowker}.

We ask which \emph{fixed} partners, independent of $D$ and its dimension,
test every finite Hermitian matrix when arbitrarily many copies of that
partner are available. Theorem~\ref{thm:classification} gives a complete
answer among finite positive semidefinite partners: precisely those with
a non-real entry. The quadrature matrix $Q$ provides the constructive
starting point. The partner is fixed; the number of copies and the
exposing event can depend on $D$.

Theorem~\ref{thm:accuracy} then quantifies what a finite depth establishes,
and Proposition~\ref{prop:sharprate} proves the depth exponent optimal.
Theorem~\ref{thm:resource} gives an explicit copy bound for every
non-real partner. Theorem~\ref{thm:noisycost} proves a matching two-parameter
order and a sharp leading constant for a noisy family, with its lower
bound covering every event. The final application gives explicit
finite-composition constraints on CHSH correlations under stated
joint-marginal assumptions. Thus the qualitative all-depth criterion
also supplies resource bounds and certificates.

We give this criterion and elementary proof without claiming priority:
the focused literature comparison has not established whether the
fixed-partner statement appeared previously. Tensor stability, the
positive-entry class, and detecting-partner constructions are established.
Dowker--Wilkes Lemma 8 already exhibits $\overline Q$, and their Theorem 4
implies the class consequence below. Here $D$ is tested against powers of
a fixed partner alone, without requiring closure under self-composition of $D$.

The distinction from self-composition is essential. In the finite normalized
setting, Dowker--Wilkes Lemma 12 gives its boundary: every self-power
$D^{\otimes k}$ is event-positive exactly when $D$ is PSD or has real
nonnegative entries \cite{dowker}. The latter exception includes $W_R$
below, whose tensor powers retain nonnegative entries. A joint measurement
framework adds constraints: requiring every coordinate partition to
strongly decohere forces an entrywise nonnegative matrix to be diagonal,
as Bo\"es--Navascu\'es explain in Section III \cite{boes}. Such constraints
occur in Open Quantum Problem 36 \cite{oqp36}; they are not assumptions of
our general matrix criterion. We make no claim to resolve a separate
self-composition problem or to establish its current open status.

\section{Definitions and the tester}
Let $H=\{1,\ldots,n\}$ be a finite nonempty set and let $D\in\C^{n\times n}$
be Hermitian. For $A\subseteq H$, write
\begin{equation}
 \mu_D(A)=\one_A^*D\one_A.
\end{equation}
We call $D$ \emph{event-positive} if $\mu_D(A)\geq0$ for every $A\subseteq H$.
It is \emph{normalized} if $\one^*D\one=1$, and \emph{strongly positive} if
$D\succeq0$. Empty events have weight zero. These definitions are matrix
conditions; no statistical interpretation is assumed.

The usual definition tests all finite event matrices \cite{historyhilbert}.
For events $A_1,\ldots,A_m$, set $B_{ja}=\one_{A_a}(j)$. Their matrix is
$B^*DB$, which is positive semidefinite whenever $D$ is, also for
overlapping events. Conversely, the singleton events recover $D$.

For another finite history set $K$ and Hermitian matrix $E$, composition means
the ordinary tensor product on $H\times K$:
\begin{equation}
 (D\otimes E)_{(j,s),(k,t)}=D_{jk}E_{st}.
\end{equation}
In the finite setting this is the product rule for a biadditive
decoherence functional \cite{boes}. Every subset of $H\times K$ is included
in the event-positivity test. Restricting the test to rectangles would lose
the detecting events used in the proof.

Define
\begin{equation}\label{eq:Q}
 \alpha=\frac{1}{1+\ii}=\frac{1-\ii}{2},\qquad
 v=\alpha\begin{pmatrix}1\\ \ii\end{pmatrix},\qquad
 Q=vv^*=\frac12\begin{pmatrix}1&-\ii\\ \ii&1\end{pmatrix}.
\end{equation}
The matrix $Q$ is positive semidefinite of rank one and
$\one^*Q\one=|\alpha(1+\ii)|^2=1$. Its two entries in the amplitude vector
have relative phase $\ii$. For $r=0$, use $Q^{\otimes0}=(1)$.
For $r\geq1$, use binary words $s\in\{0,1\}^r$ with Hamming weight $|s|$.
Then the amplitude vector $w=v^{\otimes r}$ satisfies
\begin{equation}\label{eq:amplitudes}
 w_s=\alpha^r\ii^{|s|},\qquad Q^{\otimes r}=ww^*.
\end{equation}

\begin{samepage}
\section{The fixed-partner criterion}
\begin{theorem}[Fixed quadrature criterion]\label{thm:main}
For every finite Hermitian matrix $D$, the following are equivalent:
\begin{enumerate}[label=(\roman*),itemsep=0pt]
 \item $D\succeq0$;
 \item $D\otimes Q^{\otimes r}$ is event-positive for every integer $r\geq0$.
 \item $D\otimes Q^{\otimes r}$ is event-positive for arbitrarily large
 integers $r$.
\end{enumerate}
Normalization of $D$ is not required.
\end{theorem}
\end{samepage}

\subsection{Availability of the four phases}
Let
\begin{equation}
 N_t(r)=\#\{s\in\{0,1\}^r: |s|\equiv t\pmod4\},
 \qquad t\in\{0,1,2,3\}.
\end{equation}
\begin{lemma}[Residue counts]\label{lem:counts}
For every integer $r\geq1$,
\begin{align}
 N_t(r)&=\frac14\sum_{j=0}^3\ii^{-tj}(1+\ii^j)^r,\label{eq:filter}\\
 \left|N_t(r)-2^{r-2}\right|&\leq2^{r/2-1}.\label{eq:countbound}
\end{align}
Consequently each $N_t(r)$ tends to infinity. For $r\geq4$,
$N_t(r)\geq2^{r-3}$ for every $t$.
\end{lemma}
\begin{proof}
The indicator of $k\equiv t\pmod4$ is
$\frac14\sum_{j=0}^3\ii^{j(k-t)}$. Summing it against
$\binom{r}{k}$ gives \eqref{eq:filter}. The $j=0$ term contributes
$2^{r-2}$, and the $j=2$ term vanishes because $r>0$.
The remaining two terms have magnitude $2^{r/2}/4$ each. Their sum gives
\eqref{eq:countbound}. For $r\geq4$,
$2^{r/2-1}\leq2^{r-3}$, giving the final bound.
\end{proof}

\begin{lemma}[Gaussian-integer encoding]\label{lem:encoding}
Let $g_1,\ldots,g_n\in\Z[\ii]$. For all sufficiently large $r$, there are
subsets $S_j\subseteq\{0,1\}^r$ such that
\begin{equation}\label{eq:encode}
 \sum_{s\in S_j}w_s=\alpha^r g_j\qquad(1\leq j\leq n).
\end{equation}
One can take any integer
\begin{equation}\label{eq:depthbound}
 r\geq\max\{4,\,3+\lceil\log_2 M\rceil\},\qquad
 M=\max\{1,|\operatorname{Re}g_j|,|\operatorname{Im}g_j|:1\leq j\leq n\}.
\end{equation}
The subsets $S_j$ may overlap.
\end{lemma}
\begin{proof}
For $g_j=a_j+\ii b_j$, select $\max(a_j,0)$ strings in residue class zero,
$\max(-a_j,0)$ in class two, $\max(b_j,0)$ in class one, and
$\max(-b_j,0)$ in class three. Each class has at least $M$ strings under
\eqref{eq:depthbound}, by Lemma~\ref{lem:counts}. Their phases sum to $g_j$;
\eqref{eq:amplitudes} supplies the common factor $\alpha^r$.
The selections for distinct $j$ are independent. Overlap causes no conflict
because $(j,s)$ and $(k,s)$ are distinct product histories when $j\ne k$.
\end{proof}

\subsection{Encoding a quadratic-form test as one event}
For an event $A\subseteq H\times\{0,1\}^r$, put
$S_j=\{s:(j,s)\in A\}$ and $b_j=\sum_{s\in S_j}w_s$.
Expanding the tensor product gives the useful identity
\begin{equation}\label{eq:reduction}
 \mu_{D\otimes Q^{\otimes r}}(A)
 =\sum_{j,k}D_{jk}b_j\overline{b_k}
 =y^*Dy,\qquad y_j=\overline{b_j}.
\end{equation}
The conjugation in $y$ matters: the matrix convention is $Q=ww^*$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The depth tests are nested: lifting an event by the full additional
history set preserves its weight, since $\one^*Q\one=1$.
Hence (ii) and (iii) are equivalent.
If $D\succeq0$, then $D\otimes Q^{\otimes r}\succeq0$ for every $r$,
and all its event weights are nonnegative.

Conversely, assume (ii), and choose any $z\in\Z[\ii]^n$.
Apply Lemma~\ref{lem:encoding} to $g_j=\overline{z_j}$, using one common
$r$, and form $A=\bigcup_j\{j\}\times S_j$. Then
$b_j=\alpha^r\overline{z_j}$, so \eqref{eq:reduction} becomes
\begin{equation}\label{eq:witness}
 \mu_{D\otimes Q^{\otimes r}}(A)
 =|\alpha|^{2r}z^*Dz=2^{-r}z^*Dz.
\end{equation}
Thus $z^*Dz\geq0$ for every Gaussian-integer vector. Multiplying a
Gaussian-rational vector by a common positive integer denominator shows
the same inequality on $\mathbb{Q}[\ii]^n$. This set is dense in $\C^n$,
and $z\mapsto z^*Dz$ is continuous, so the inequality holds on $\C^n$.
Hence $D\succeq0$.
\end{proof}

\begin{corollary}[Eventual failure and finite certificates]\label{cor:finite}
If a finite Hermitian $D$ is not positive semidefinite, then at every
sufficiently large depth $r$ there is an event $A_r$ with
$\mu_{D\otimes Q^{\otimes r}}(A_r)<0$.
For a specified negative Gaussian-integer direction $z$,
\eqref{eq:depthbound} gives a sufficient onset: at every depth satisfying
that bound, the construction gives weight $2^{-r}z^*Dz<0$.
\end{corollary}
\begin{proof}
A strictly negative complex direction has a neighborhood of strictly
negative directions. That neighborhood contains a Gaussian-rational vector;
clearing denominators gives the required $z$. Equation~\eqref{eq:witness}
and Lemma~\ref{lem:encoding} give an event at every depth satisfying the
bound.
\end{proof}

\begin{remark}[Nested depth tests]\label{rem:nested}
Lift any event at depth $r$ to its product with $\{0,1\}$ at depth $r+1$.
Its weight is unchanged, because $\one^*Q\one=1$.
More generally, for any normalized Hermitian partner $E$ on $K$,
$\mu_{D\otimes E^{\otimes(r+1)}}(A\times K)
=\mu_{D\otimes E^{\otimes r}}(A)$.
Thus event positivity at depth $r+1$ implies it at depth $r$, and a failure
at any depth persists at every greater depth. A non-positive-semidefinite
$D$ passes an initial, finite segment of depths, possibly empty.
\end{remark}

\begin{corollary}[A class containing the fixed tester]\label{cor:class}
Let $\mathcal C$ be a tensor-closed class of normalized, event-positive,
finite Hermitian matrices containing $Q$. Then every member of
$\mathcal C$ is positive semidefinite. If $\mathcal C$ is
inclusion-maximal among such classes containing $Q$, it is precisely the
class $\mathcal S$ of normalized positive semidefinite finite matrices.
\end{corollary}
\begin{proof}
For $D\in\mathcal C$, tensor closure gives event positivity of
$D\otimes Q^{\otimes r}$ at all depths. Theorem~\ref{thm:main} implies
$D\succeq0$. The class $\mathcal S$ contains $Q$, is tensor-closed, and
contains $\mathcal C$, so maximality gives equality.
\end{proof}
This also follows from Dowker--Wilkes Theorem 4, since $Q$ lies outside
the positive-entry class \cite{dowker}. No new class-uniqueness theorem
is claimed.

\section{Two explicit normalized examples}
The examples separate event positivity from strong positivity and show why
the phase content of the partner matters.

\subsection{A purely imaginary negative direction}
Set
\begin{equation}
 W_I=\begin{pmatrix}1/2&-\ii\\\ii&1/2\end{pmatrix}.
\end{equation}
Its four event weights are $0,1/2,1/2,1$. Its eigenvalues are $3/2$ and
$-1/2$, and $z=(1,-\ii)^T$ satisfies $z^*W_Iz=-1$.
With one copy of $Q$, choose $S_1=\{0\}$ and $S_2=\{1\}$. The corresponding
event $A_I=\{(1,0),(2,1)\}$ has
\begin{equation}
 \mu_{W_I\otimes Q}(A_I)=\tfrac12(-1)=-\tfrac12.
\end{equation}

Every real, entrywise nonnegative Hermitian partner $E$ fails to expose this
matrix. Indeed, on a real event indicator the imaginary skew-symmetric part
of $W_I\otimes E$ contributes zero, while
$\operatorname{Re}(W_I)\otimes E=\tfrac12 I\otimes E$ is entrywise
nonnegative. Every event weight is therefore nonnegative. This is a special
case of Dowker--Wilkes Lemma 7 \cite{dowker}.

\subsection{A real negative direction}
Set
\begin{equation}
 W_R=\frac16\begin{pmatrix}1&2\\2&1\end{pmatrix}.
\end{equation}
Its event weights are $0,1/6,1/6,1$ and its eigenvalues are $1/2$ and
$-1/6$. With $z=(1,-1)^T$ we have $z^*W_Rz=-1/3$.
Two copies of $Q$ contain the phases needed: take $S_1=\{00\}$ and
$S_2=\{11\}$. For $A_R=\{(1,00),(2,11)\}$,
\begin{equation}
 \mu_{W_R\otimes Q^{\otimes2}}(A_R)=\tfrac14(-\tfrac13)=-\tfrac1{12}.
\end{equation}
In contrast, $W_R$ and all its tensor products with real entrywise
nonnegative partners are event-positive, because all entries of those
products are nonnegative. This is an example from the known positive-entry
composition class, rather than a new counterexample to its tensor closure.

\section{Why unbounded tester depth is necessary}
Theorem~\ref{thm:main} uses every finite depth. A finite certificate exists
for each failure, but the needed depth cannot be bounded uniformly in $D$.

\begin{proposition}[No uniform finite depth]\label{prop:depth}
For every integer $R\geq0$, there exists a normalized, event-positive,
Hermitian $2\times2$ matrix $D_R$ that is not positive semidefinite, although
$D_R\otimes Q^{\otimes r}$ is event-positive for every $0\leq r\leq R$.
\end{proposition}
\begin{proof}
Let $u=(1,\sqrt2)^T$, and let $P=uu^*/3$ be the orthogonal projector onto
$\C u$. Set $D_0=I-P$, so that
\begin{equation}
 D_0=\frac13\begin{pmatrix}2&-\sqrt2\\-\sqrt2&1\end{pmatrix},\qquad
 \one^*D_0\one=\frac{3-2\sqrt2}{3}>0.
\end{equation}
For all events and depths $0\leq r\leq R$, \eqref{eq:reduction} produces
a finite collection of vectors $y$ of the form
$\overline{\alpha}^{r}g$, with $g\in\Z[\ii]^2$ (also at $r=0$).
No nonzero such vector lies in $\C u$. Otherwise the ratio of its two
coordinates would be $\sqrt2$, although a ratio of nonzero Gaussian integers
belongs to $\mathbb{Q}[\ii]$, whose real elements are rational.
Thus $y^*D_0y>0$ for each nonzero test vector.

There are only finitely many vectors at these depths. Choose $\varepsilon>0$
small enough that
\begin{equation}
 y^*(D_0-\varepsilon P)y\geq0
\end{equation}
for all of them: vectors with $y^*Py=0$ need no restriction, and for the
others choose $\varepsilon<y^*D_0y/(y^*Py)$.
Also require
\begin{equation}
 \varepsilon<\frac{3-2\sqrt2}{3+2\sqrt2},
\end{equation}
so $c=\one^*(D_0-\varepsilon P)\one>0$.
Then $D_R=(D_0-\varepsilon P)/c$ is normalized and passes every stated
event test. Its eigenvalue on $u$ is $-\varepsilon/c<0$.
The $r=0$ tests include ordinary event positivity of $D_R$.
\end{proof}

Bo\"es--Navascu\'es Lemma 2 and Dowker--Wilkes Lemma 12 give related
self-composition results \cite{boes,dowker}. Here the repeated factor is
the fixed external partner $Q$, rather than the tested matrix $D$.

\begin{proposition}[Any finite family of finite partners]\label{prop:general}
Fix $n\geq2$ and finitely many finite positive semidefinite matrices
$E_1,\ldots,E_m$. There is a normalized, event-positive Hermitian
$n\times n$ matrix $D\not\succeq0$ for which every $D\otimes E_\ell$ is
event-positive. In particular, this holds for the finite family
$E^{\otimes r}$, $0\leq r\leq R$, for any fixed finite positive
semidefinite $E$ and any finite $R$.
\end{proposition}
\begin{proof}
Include the scalar partner $(1)$ in the family. For an event
$A\subseteq H\times K_\ell$ in the composite history space of $D$ and
$E_\ell$, let $X_{A,\ell}$ have rows equal to the real indicator vectors
of its slices. Set
\begin{equation}
 F_{A,\ell}=\overline{X_{A,\ell}E_\ell X_{A,\ell}^T}\succeq0,
 \qquad
 \mu_{D\otimes E_\ell}(A)=\operatorname{tr}(DF_{A,\ell}).
\end{equation}
There are only finitely many $F_{A,\ell}$. Choose a unit vector $u$ whose line
is neither $\C\one$ nor the range of any nonzero rank-one $F_{A,\ell}$.
This is possible because finitely many lines cannot exhaust $\C^n$.
Put $P=uu^*$ and $D_0=I-P$. For each nonzero $F_{A,\ell}$,
\begin{equation}
 \operatorname{tr}(D_0F_{A,\ell})>0.
\end{equation}
Indeed, this trace is zero for a positive semidefinite $F_{A,\ell}$ only if its
range lies in $\C u$, which was excluded. Also
$\one^*D_0\one>0$. Choose $\varepsilon>0$ small enough to preserve
all these finitely many strict inequalities for $D_0-\varepsilon P$,
and to preserve its positive normalization
$c=\one^*(D_0-\varepsilon P)\one$.
Then $D=(D_0-\varepsilon P)/c$ passes all tests and has eigenvalue
$-\varepsilon/c<0$ on $u$. The scalar partner gives ordinary event
positivity. No normalization assumption on the partners was needed.
\end{proof}

Thus finitely many finite partners impose finitely many linear event
inequalities and leave room just outside the positive semidefinite cone.
The irrational-direction proof above gives an explicit choice of direction
for the particular tester $Q$ at every bounded depth.

This is a limitation of a uniform finite-depth criterion, not a claim that
testing all events at a selected depth is computationally efficient. At
depth $r$ there are $n2^r$ product histories and $2^{n2^r}$ possible events.
Given a negative Gaussian-integer direction, the construction selects an
event directly and avoids enumerating all events. Finding such a direction
can already be done by conventional matrix methods; no advantage over
ordinary positive-semidefiniteness tests is claimed.

\section{A fixed quantum projector-history tester}\label{sec:quantum}
Use Bo\"es--Navascu\'es Definition 4 with $m=2$ \cite{boes}, taking
\begin{equation}
 \psi=\frac1{\sqrt2}\begin{pmatrix}1\\\ii\end{pmatrix},\qquad
 E_0=\begin{pmatrix}1&0\\0&0\end{pmatrix},\quad E_1=I-E_0,\qquad
 F_0=\frac12\begin{pmatrix}1&1\\1&1\end{pmatrix},\quad F_1=I-F_0.
\end{equation}
Notice that $\psi\psi^*=Q$; the amplitude vector $v$ in \eqref{eq:Q}
is $\sqrt2\,\alpha\psi$ and differs from $\psi$ only by a global phase.
Write $C_{ab}=F_bE_a$ for $(a,b)\in\{0,1\}^2$, and define
\begin{equation}
 G_{(a,b),(a',b')}=
 \psi^*E_{a'}F_{b'}F_bE_a\psi
 =\operatorname{tr}(C_{ab}\psi\psi^*C_{a'b'}^*).
\end{equation}
In the order $(0,0),(0,1),(1,0),(1,1)$,
\begin{equation}\label{eq:G}
 G=\frac14\begin{pmatrix}
 1&0&-\ii&0\\
 0&1&0&\ii\\
 \ii&0&1&0\\
 0&-\ii&0&1
 \end{pmatrix}.
\end{equation}
In fact $G=D_{|\psi\rangle}$ in their Definition 4 notation: an
uncoarsened quantum functional fixed independently of $D$.
It is positive semidefinite of rank two, and is the
complex conjugate of the conventional Gram matrix of the branch vectors.
Since $\sum_{a,b}C_{ab}=I$, it is normalized.

Partition its histories into
$L_0=\{(0,0),(1,1)\}$ and $L_1=\{(0,1),(1,0)\}$, and let $B$ be their
four-by-two incidence matrix. Directly,
\begin{equation}\label{eq:quantumcoarse}
 B=\begin{pmatrix}1&0\\0&1\\0&1\\1&0\end{pmatrix},\qquad B^*GB=Q.
\end{equation}
Equivalently, with $C_j=\sum_{(a,b)\in L_j}C_{ab}$,
$C_0\psi=\alpha\psi$ and $C_1\psi=\ii\alpha\psi$.

\begin{corollary}[Fixed four-history quantum tester]\label{cor:quantum}
For every finite Hermitian matrix $D$,
\begin{equation}
 D\succeq0
 \quad\Longleftrightarrow\quad
 D\otimes G^{\otimes r}\text{ is event-positive for every }r\geq0.
\end{equation}
Consequently a tensor-closed class of normalized event-positive finite
matrices containing this particular quantum $G$ consists of strongly
positive matrices, even without assuming closure under coarse-graining.
\end{corollary}
\begin{proof}
Let $B_r=B^{\otimes r}$, with $B_0=(1)$. Then
$B_r^*G^{\otimes r}B_r=Q^{\otimes r}$. Each row of $B_r$ contains exactly
one entry equal to one and otherwise zeros. Thus for any event indicator
$x$ on $H\times\{0,1\}^r$, $(I_n\otimes B_r)x$ is an event indicator on
the finer history space, and
\begin{equation}
 x^*(D\otimes Q^{\otimes r})x
 =\big((I_n\otimes B_r)x\big)^*(D\otimes G^{\otimes r})
   \big((I_n\otimes B_r)x\big).
\end{equation}
Event positivity of all the finer composites therefore implies the
criterion in Theorem~\ref{thm:main}. Conversely, $D\succeq0$ implies
$D\otimes G^{\otimes r}\succeq0$. The class conclusion follows by tensor
closure, as in Corollary~\ref{cor:class}.
\end{proof}

The class consequence also follows from Dowker--Wilkes Theorem 4 because
$G$ lies outside the positive-entry class \cite{dowker}. The fixed-power
equivalence above does not require class closure.

$G$ is the raw quantum functional; $Q$ is its induced functional on a
two-block event algebra, not a single-time projective outcome matrix.
Since $Q_{01}=-\ii/2\ne0$, that partition is not strongly decoherent.
No nondisturbing record readout of the blocks is asserted. The corollary
requires nonnegative weights on the full composite event algebras,
without asserting experimental measurability of every event.

\section{Classification of all finite positive semidefinite partners}\label{sec:classification}
Call a finite positive semidefinite matrix $E$ \emph{universal} if, for
every finite Hermitian $D$, event positivity of $D\otimes E^{\otimes r}$
for all $r\geq0$ implies $D\succeq0$. The reverse implication is automatic.
Reality below refers to entries in the given history basis: arbitrary
unitary changes of coordinates need not preserve event indicators.

\begin{theorem}[Universal-partner classification]\label{thm:classification}
A finite positive semidefinite partner $E$ is universal if and only if
it has a non-real entry. Neither rank one nor normalization is required.
\end{theorem}
\begin{proof}
If $E$ is real, the normalized matrix $W_I$ from Section 4 passes all
its powers. Indeed, for every real event vector $x$,
\begin{equation}
 x^*(W_I\otimes E^{\otimes r})x
 =\tfrac12 x^*(I_2\otimes E^{\otimes r})x\geq0,
\end{equation}
although $W_I$ has a negative eigenvalue. The imaginary skew-symmetric
part does not contribute.

Now let $E$ have a non-real entry. Restrict to a two-history principal
submatrix $A=\left(\begin{smallmatrix}a&c\\\overline c&b\end{smallmatrix}\right)$
with $\operatorname{Im}c\ne0$. Every event for $D\otimes A^{\otimes r}$
is an event for $D\otimes E^{\otimes r}$, supported on the chosen letters.
Choose a dyadic integer $m=2^p$ and $\omega=e^{2\pi\ii/m}$ such that
\begin{equation}\label{eq:fourierpeak}
 h_j=a+b+2\operatorname{Re}(c\omega^j),\quad 0\leq j<m,
 \qquad \lambda=h_{j_0}>h_j\quad(j\ne j_0),
\end{equation}
and $\omega^{j_0}$ is non-real. Such a grid exists: the continuous maximum
occurs at angle $-\arg c$, distinct from $0$ and $\pi$. On a sufficiently
fine dyadic grid its nearest points are non-real. If two points tie,
doubling the grid makes their midpoint the unique maximum.

Put $p_j=(1,\omega^j)^T$, so $h_j=p_j^*Ap_j\geq0$ and $\lambda>0$.
Positive-semidefinite Cauchy--Schwarz gives
\begin{equation}\label{eq:fouriergap}
 \gamma:=\max_{(j,k)\ne(j_0,j_0)}
 \frac{|p_j^*Ap_k|}{\lambda}<1,
 \qquad |p_j^*Ap_k|\leq\sqrt{h_jh_k}.
\end{equation}
Let $R_r$ be the zero-one incidence matrix selecting binary words by
Hamming weight modulo $m$: $(R_r)_{s,t}=\one_{\{|s|\equiv t\pmod m\}}$.
The roots-of-unity filter gives
\begin{equation}\label{eq:fouriercoarse}
 (R_r^*A^{\otimes r}R_r)_{t,u}
 =\frac1{m^2}\sum_{j,k=0}^{m-1}
       \omega^{jt-ku}(p_j^*Ap_k)^r.
\end{equation}
Consequently
\begin{equation}\label{eq:rootlimit}
 m^2\lambda^{-r}R_r^*A^{\otimes r}R_r\longrightarrow ww^*,
 \qquad w_t=\omega^{j_0t},
\end{equation}
with entrywise error at most $(m^2-1)\gamma^r$.

Retain columns $0$ and $1$ of $R_r$, calling the resulting selector $T_r$.
Then $V_r=m^2\lambda^{-r}T_r^*A^{\otimes r}T_r\to vv^*$, where
$v=(1,\zeta)^T$ and $\zeta=\omega^{j_0}$. Its order
$d=m/\gcd(m,j_0)$ is a power of two at least four. With $\ell=d/4$,
$\zeta^\ell=\pm\ii$. In $(vv^*)^{\otimes\ell}$, selecting the histories
$0^\ell$ and $1^\ell$ gives $2Q$ or $2\overline Q$.
A swap of the two selected histories in the latter case gives $2Q$.
Let $J$ denote this ordered two-column selector, and set
\begin{equation}\label{eq:extractQ}
 Q_r=\tfrac12 J^*V_r^{\otimes\ell}J\longrightarrow Q.
\end{equation}

Suppose all $D\otimes E^{\otimes n}$ are event-positive. For each fixed
$k$, every event weight of $D\otimes Q_r^{\otimes k}$ is a positive
scalar multiple of an event weight of $D\otimes A^{\otimes r\ell k}$.
To verify that it is an event, each selector above has disjoint zero-one
columns, so every row contains at most one $1$. Their tensor products
and compositions also take event indicators to event indicators.
For each fixed event, taking $r\to\infty$ preserves nonnegativity.
Thus $D\otimes Q^{\otimes k}$ is event-positive for every $k$, and
Theorem~\ref{thm:main} gives $D\succeq0$.
\end{proof}

The limit proves existence of a finite certificate: a strictly negative
event for a fixed $Q$ power remains negative for all sufficiently large
finite $r$ in \eqref{eq:extractQ}. Only copies of the original $E$ occur
in the lifted event. Positive rescaling is used to compare signs, not
asserted to be a physical preparation operation. The full root-cycle
limit in \eqref{eq:rootlimit} has $\one^*ww^*\one=0$; it is not a
normalized decoherence functional. No normalization of that auxiliary
matrix is needed.

For any nonzero PSD $E$, a positive diagonal entry $E_{ss}$ also shows
that failure is permanent: append the single history $s$ to a failing
event, multiplying its weight by $E_{ss}>0$. Thus the all-depth condition
can equivalently be imposed at arbitrarily large depths, without a
normalization hypothesis on $E$.

The distinction from a tensor-closed-class result is substantive. For
example, $E=\left(\begin{smallmatrix}1&-1/2\\-1/2&1\end{smallmatrix}\right)$
is normalized and positive definite. Its negative entry brings it under
the class consequence of Dowker--Wilkes Theorem 4, but its reality makes
it fail as a universal fixed-power tester for complex $D$.
The tested matrix is used only once in Theorem~\ref{thm:classification}.

There is related quantum-resource literature: arbitrary non-real density
matrices asymptotically yield a maximally imaginary qubit under general
real quantum operations, with exact many-copy fidelities and exponential
Chernoff convergence rates \cite{imaginarity}. Those operations need not
preserve zero-one event indicators. Our copy-cost target is a negative
event sign, not a normalized output state at prescribed fidelity or
success probability; the two resource costs must not be identified. The proof here uses only history
restriction and disjoint event incidence maps, with positive rescaling
and limits to transfer inequalities. The known value of nonreality as a
resource is not claimed as new, and priority of this particular
composition criterion remains unestablished.

\subsection{A noisy partner with an explicit exposing event}
For $0\leq\eta\leq1$, let
\begin{equation}\label{eq:noisypartner}
 E_\eta=\frac12\begin{pmatrix}1&-\ii\eta\\\ii\eta&1\end{pmatrix}.
\end{equation}
It is normalized, has eigenvalues $(1\pm\eta)/2$, and is universal
exactly when $\eta>0$. In particular, purity is unnecessary.
For the real matrix $W_R$ of Section 4, choose the event whose first
slice consists of words of weight $0$ modulo $4$, and whose second slice
consists of words of weight $2$ modulo $4$. At every $r\geq1$ its weight is
\begin{equation}\label{eq:noisyevent}
 \mu_r=\frac{6+6\eta^r\cos(\pi r/2)-(1+\eta)^r-(1-\eta)^r}{48}.
\end{equation}
For a direct derivation, write these two indicator vectors as
$(e+f)/2$ and $(e-f)/2$, where
$e_s=\one_{\{|s|\text{ even}\}}$ and $f_s=\cos(\pi|s|/2)$.
Their event weight is
$(3e^*E_\eta^{\otimes r}e-f^*E_\eta^{\otimes r}f)/12$.
The two quadratic forms equal
$[1+\eta^r\cos(\pi r/2)]/2$ and
$[(1+\eta)^r+(1-\eta)^r]/4$, respectively, by the four-mode filter.
This proves \eqref{eq:noisyevent}.

If $\eta>0$, any odd $r>\log6/\log(1+\eta)$ makes this event negative.
Exact enumeration of the formula and an independent residue recurrence
give first negative depths $178,19,5,2$ for
$\eta=1/100,1/10,1/2,1$, respectively. These refer to this event family,
not the optimal onset among all events. At $\eta=0$ it never fails.
This is a finite mathematical noise example, not a claim about a
laboratory's attainable preparations or event readouts.

\section{Finite-depth accuracy and its optimal rate}\label{sec:quantitative}
The absence of a uniform exact depth does not prevent quantitative
certification. Put
\begin{equation}
 m_r=\min_tN_t(r),\qquad B_r=\max_tN_t(r),\qquad
 T_+(D)=\sum_j\max(D_{jj},0).
\end{equation}
Here $m_r\geq1$ for $r\geq3$, and $m_r\geq2^{r-3}$ for $r\geq4$.

\begin{theorem}[Finite-depth spectral bound]\label{thm:accuracy}
Let $D$ be a finite Hermitian matrix, $r\geq3$, and $\varepsilon\geq0$.
If every event of $D\otimes Q^{\otimes r}$ has weight at least
$-\varepsilon$, then
\begin{equation}\label{eq:accuracy}
 \lambda_{\min}(D)\geq
 -\frac{T_+(D)/2+2^r\varepsilon}{m_r^2}.
\end{equation}
In particular, exact event positivity at that depth implies
\begin{equation}\label{eq:traceaccuracy}
 D+\frac{\operatorname{tr}D}{2m_r^2}I\succeq0.
\end{equation}
For $r\geq4$, the general lower bound is at least
$-32n\|D\|_{\rm op}4^{-r}-64\varepsilon2^{-r}$.
\end{theorem}
\begin{proof}
Take a unit eigenvector $u$ for $\lambda_{\min}(D)$. Independently round
each real and imaginary coordinate of $m_ru$ to its adjacent integers,
choosing the two probabilities to preserve its mean. Integers are kept
fixed. The resulting Gaussian-integer vector $Z$ lies in the box with
real and imaginary coordinates between $-m_r$ and $m_r$.
Each realization is therefore encoded by Lemma~\ref{lem:encoding}'s
construction at depth $r$. Write $Z=m_ru+F$. Independence and unbiasedness
give $\mathbb EF=0$ and $\mathbb E(\overline F_jF_k)=0$ for $j\ne k$,
while $v_j=\mathbb E|F_j|^2\leq1/2$. Thus
\begin{equation}\label{eq:rounding}
 -2^r\varepsilon\leq\mathbb E[Z^*DZ]
 =m_r^2\lambda_{\min}(D)+\sum_jD_{jj}v_j
 \leq m_r^2\lambda_{\min}(D)+\tfrac12T_+(D).
\end{equation}
This gives \eqref{eq:accuracy}. For exact event positivity,
$D_{jj}\geq0$ by lifting a singleton through the full normalized partner,
so $T_+(D)=\operatorname{tr}D$. Finally
$T_+(D)\leq n\|D\|_{\rm op}$ and $m_r\geq2^{r-3}$ give the stated constants.
\end{proof}

The rounding is only an averaging argument: at least one deterministic
event has weight at most
$2^{-r}[m_r^2\lambda_{\min}(D)+T_+(D)/2]$.
It assumes no random physical mechanism. Unlike holding a single integer
witness fixed, using the increasing capacity can amplify a negative
event weight. The tolerance in \eqref{eq:accuracy} is uniform absolute
error in event weights, not noise in matrix entries or an experimentally
established error model; general event weights need not be probabilities
bounded by one. The upper bounds also apply to $G$ at the same depth,
by the exact event lift in Section~\ref{sec:quantum}.

\begin{proposition}[Sharp depth exponent]\label{prop:sharprate}
For every $r\geq3$, set $t=1/(3B_r)$ and
\begin{equation}\label{eq:rationallower}
 D_r=\frac1{1-2t-t^2}
 \begin{pmatrix}0&-t\\-t&1-t^2\end{pmatrix}.
\end{equation}
Then $D_r$ is normalized and passes every $Q$-depth through $r$, but
\begin{equation}
 \frac{-\lambda_{\min}(D_r)}{\|D_r\|_{\rm op}}=\frac1{9B_r^2}.
\end{equation}
Since $B_r=\Theta(2^r)$, the $4^{-r}$ rate cannot be improved in general,
even in dimension two. Numerical constants and dimension dependence are
not claimed optimal.
\end{proposition}
\begin{proof}
Every depth-$r$ event gives a Gaussian-integer vector $g$ whose real and
imaginary coordinates have absolute value at most $B=B_r$.
Write $g_2=a+\ii b$. Then
$\operatorname{Re}(\overline g_1g_2)\leq B(|a|+|b|)$ and
$|g_2|^2\geq|a|+|b|$. The numerator matrix in \eqref{eq:rationallower}
therefore gives
\begin{equation}
 (1-t^2)|g_2|^2-2t\operatorname{Re}(\overline g_1g_2)
 \geq(1-t^2-2tB)(|a|+|b|)\geq0,
\end{equation}
since the last coefficient is at least $2/9$. Its eigenvalues are $1$
and $-t^2$, and its full-event weight $1-2t-t^2\geq2/9$ is positive.
Normalization and nesting prove all the claims.
\end{proof}

The $\varepsilon2^{-r}$ tolerance scale is also unavoidable under the
general approximate premise. The maximum subset weight of $Q^{\otimes r}$ is
\begin{equation}
 C_r=2^{-r}\{\max(N_0,N_2)^2+\max(N_1,N_3)^2\}=\Theta(2^r).
\end{equation}
Indeed, its Gaussian subset sums fill
$[-N_2,N_0]+\ii[-N_3,N_1]$ on the integer lattice, and the maximum squared
modulus is a corner. The normalized matrix
$\operatorname{diag}(-\varepsilon/C_r,1+\varepsilon/C_r)$ has every
depth-$r$ weight at least $-\varepsilon$, with equality attained, and
minimum eigenvalue $-\varepsilon/C_r$. This example assumes approximate
event positivity; it does not satisfy exact base event positivity.
Both sharpness examples concern $Q$, without claiming they pass the
additional events of $G$.

\section{Copy cost for general partners}\label{sec:resources}
The classification has an explicit quantitative form. A direct averaging
argument supplies a bound without first extracting an approximate $Q$.
Here and below, the copy count measures tensor depth, not the computational
cost of searching or reading the exponentially large event algebra.

\begin{theorem}[General finite-copy bound]\label{thm:resource}
Let $D\in\C^{n\times n}$ be Hermitian with
$\lambda_{\min}(D)=-\Delta<0$ and $L=\|D\|_{\rm op}$. Suppose that the
PSD partner $E$ has a principal block
\[
 A=\begin{pmatrix}a&c\\\bar c&b\end{pmatrix},\qquad \Im c\ne0.
\]
Put $S=a+b$, $R=|c|$, and
\begin{equation}\label{eq:resourceparameters}
 \Lambda=S+2R,\quad h_0=S+2\Re c,\quad
 h_-=S+\frac{2\Re(c^2)}R,\quad
 \rho=\frac{\max\{S,h_0,h_-\}}\Lambda.
\end{equation}
Then $1/2\le\rho<1$. At every integer depth
\begin{equation}\label{eq:resourcebound}
 r\ge\left\lceil\frac{\log\bigl(2(8n+1)L/\Delta\bigr)}{-\log\rho}
       \right\rceil,
\end{equation}
some event of $D\otimes E^{\otimes r}$ has weight at most
$-\Delta\Lambda^r/32$. More generally, exact event positivity at depth
$r$ implies
\begin{equation}\label{eq:generalaccuracy}
 \lambda_{\min}(D)\ge-(8n+1)\|D\|_{\rm op}\rho^r.
\end{equation}
\end{theorem}
\begin{proof}
PSD gives $R^2\le ab$ and $0<R\le S/2$.
Set $\zeta=\bar c/R$. The vectors $(1,\zeta)$, $(1,\bar\zeta)$,
and $(1,1)$ have $A$-quadratic forms $\Lambda,h_-,h_0$, respectively.
The latter two are nonnegative and strictly smaller than $\Lambda$:
writing $c=Re^{\ii\phi}$ gives $\cos\phi<1$ and $\cos2\phi<1$.
Also $0<S<\Lambda$. This proves the assertion about $\rho$.

Choose a unit eigenvector $u$ with $Du=-\Delta u$. Average over
$\chi\in\{1,\ii,-1,-\ii\}$. Conditional on $\chi$, independently include
each history $(j,s)$, $s\in\{0,1\}^r$, in an event with probability
\begin{equation}\label{eq:eventprofile}
 p_{j,s}=\frac12+\frac12\Re(\chi u_j\zeta^{|s|}).
\end{equation}
These probabilities lie in $[0,1]$. This is a finite mathematical
distribution over ordinary events, not an assumed physical random law
or a phase-control operation.

Let $X$ be its zero-one indicator and $M=D\otimes A^{\otimes r}$.
Conditional independence gives
$\mathbb E[X^*MX\mid\chi]=p^*Mp+\sum_{j,s}M_{js,js}p_{j,s}(1-p_{j,s})$.
Expand the mean profile into its three modes:
\[
 p_j=\tfrac12\one+\tfrac14\chi u_j(1,\zeta)^{\otimes r}
             +\tfrac14\overline{\chi u_j}(1,\bar\zeta)^{\otimes r}.
\]
The four-phase average kills every mixed mode. Moreover,
$\mathbb E_\chi[p_{j,s}(1-p_{j,s})]=1/4-|u_j|^2/8$.
Tensor factorization therefore gives the exact identity
\begin{align}\label{eq:resourceidentity}
 \mathbb E[X^*MX]
 ={}&-\frac{\Delta\Lambda^r}{16}
   +\frac{\bar u^*D\bar u}{16}h_-^r
   +\frac{\one^*D\one}{4}h_0^r \nonumber\\
 &+S^r\left(\frac{\operatorname{tr}D}{4}
       -\frac18\sum_jD_{jj}|u_j|^2\right).
\end{align}
The diagonal-variance term is at most $T_+(D)S^r/4$; its coefficients
are nonnegative and at most $1/4$. Using
$\bar u^*D\bar u\le L$, $\one^*D\one\le nL$, and $T_+(D)\le nL$ yields
\begin{equation}\label{eq:resourceaverage}
 \mathbb E[X^*MX]\le\frac{\Lambda^r}{16}
       \left[-\Delta+(8n+1)L\rho^r\right].
\end{equation}
The depth in \eqref{eq:resourcebound} makes the bracket at most
$-\Delta/2$. At least one deterministic event has weight no greater than
the average. Restricting each partner copy to the two selected histories
lifts it to $E^{\otimes r}$ with exactly the same weight.
If every event is nonnegative, \eqref{eq:resourceaverage} instead gives
\eqref{eq:generalaccuracy}; the case $D\succeq0$ is immediate.
\end{proof}

The argument also gives a finite deterministic search: select one of the
four phases with conditional mean at most the overall mean, then fix
each indicator to zero or one without increasing its conditional mean.
It introduces no physical stochastic mechanism. The number of indicators
is $n2^r$; no efficient algorithm or experimentally accessible event
description is claimed.

The partner dependence is invariant under positive rescaling. With
$\kappa=2R/S\le1$ and $\phi=\arg c$,
\begin{equation}\label{eq:resourcebeta}
 1-\rho=\frac{\kappa}{1+\kappa}
       \min\{1,1-\cos\phi,1-\cos2\phi\},\qquad
 \kappa=\frac{R}{\sqrt{ab}}\frac{2\sqrt{ab}}{a+b}.
\end{equation}
Thus both off-diagonal coherence and diagonal imbalance affect this
bound. It does not diverge merely because $A$ approaches rank one.
The elementary inequality
$\min\{1,1-\cos\phi,1-\cos2\phi\}\ge\sin^2\phi/2$ gives
\begin{equation}\label{eq:imaginarybound}
 1-\rho\ge\frac{(\Im c)^2}{R(S+2R)}.
\end{equation}
Consequently, replacing the depth in \eqref{eq:resourcebound} by
$\lceil R(S+2R)(\Im c)^{-2}\log(2(8n+1)L/\Delta)\rceil$ also suffices.
For $E_\eta$ in \eqref{eq:noisypartner}, the sharper exact parameter is
$\rho=(1+\eta)^{-1}$. Its cost is therefore
$O(\eta^{-1}\log(nL/\Delta))$ for $0<\eta\le1$.
This general bound is not optimal for every partner: at $Q=E_1$ it gives
$2^{-r}$ in \eqref{eq:generalaccuracy}, whereas
Theorem~\ref{thm:accuracy} gives the sharper, optimal $4^{-r}$ rate.

\subsection{An all-event lower bound and sharp weak-imaginary cost}
For $0<\delta<1$, introduce the normalized event-positive matrix
\begin{equation}\label{eq:gapfamily}
 D_\delta=\frac14
 \begin{pmatrix}1-\delta&1+\delta\\1+\delta&1-\delta\end{pmatrix}.
\end{equation}
Its eigenvalues are $1/2$ and $-\delta/2$, so its relative negative
spectral gap is $\delta$. The earlier $W_R$ is $D_{1/3}$.
Let $N_*(\delta,\eta)$ be the least depth at which \emph{any} event of
$D_\delta\otimes E_\eta^{\otimes N}$ is negative. The classification
makes this finite for $0<\delta<1$ and $0<\eta\le1$.

\begin{theorem}[Sharp noisy-partner copy cost]\label{thm:noisycost}
For $0<\eta,\delta<1$, put
\begin{equation}\label{eq:noisycostparameters}
 a_\eta=\operatorname{artanh}\eta,\quad b_\eta=\log\cosh a_\eta,
 \quad c_\delta=\operatorname{arcosh}(1/\delta),\quad
 t_\delta=\sqrt{1-\delta^2}.
\end{equation}
Whenever $a_\eta-b_\eta/t_\delta>0$,
\begin{equation}\label{eq:noisysandwich}
 \frac{c_\delta}{a_\eta}<N_*(\delta,\eta)
 \le\frac{c_\delta}{a_\eta-b_\eta/t_\delta}+2.
\end{equation}
In particular,
\begin{equation}\label{eq:uniformsharp}
 \lim_{\eta\downarrow0}\ \sup_{0<\delta\le1/2}
 \left|\frac{\eta N_*(\delta,\eta)}{\operatorname{arcosh}(1/\delta)}-1\right|=0.
\end{equation}
Uniformly for $0<\eta,\delta\le1/2$, the optimal first depth obeys
\begin{equation}\label{eq:jointorder}
 \frac{3}{4\eta}\log\frac1\delta<N_*(\delta,\eta)
 \le\frac3\eta\log\frac1\delta+2.
\end{equation}
The lower bounds quantify over all events; the upper bounds use the
explicit residue event described below.
\end{theorem}
\begin{proof}
Define
\[
 A_N=\frac{(1+\eta)^N+(1-\eta)^N}{2},\qquad
 m_N=(1-\eta^2)^{\lfloor N/2\rfloor},\qquad
 K_N=2^N\Re(E_\eta^{\otimes N}),
\]
where the real part is entrywise. If
$Y=\left(\begin{smallmatrix}0&-\ii\\\ii&0\end{smallmatrix}\right)$,
then $K_N$ is the half-sum of $(I+\eta Y)^{\otimes N}$ and
$(I-\eta Y)^{\otimes N}$. The commuting single-site $Y$ operators give
its eigenvalues
\begin{equation}\label{eq:realspectrum}
 (1-\eta^2)^{N/2}\cosh(a_\eta s),\qquad
 s=-N,-N+2,\ldots,N.
\end{equation}
Their maximum is $A_N$ and minimum is $m_N$, including $N=0$.
For the real zero-one slices $x,y$ of an arbitrary event, put
$v=x+y$ and $w=x-y$. Since $D_\delta$ is real, its event weight is
\begin{align}\label{eq:alleventlower}
 \mu&=\frac{2^{-N}}4(v^TK_Nv-\delta w^TK_Nw)\nonumber\\
 &\ge\frac{2^{-N}}4\bigl[(m_N-\delta A_N)(\|x\|^2+\|y\|^2)
                      +2(m_N+\delta A_N)x^Ty\bigr].
\end{align}
It is therefore nonnegative whenever $\delta A_N\le m_N$.
The ratio $A_N/m_N$ is $\cosh(Na_\eta)$ for even $N$ and
$\cosh(Na_\eta)/\cosh a_\eta$ for odd $N$. Thus every depth with
$Na_\eta\le c_\delta$ passes, proving the strict lower bound.

For an upper bound, let $x$ indicate weights $0$ modulo $4$ and $y$
weights $2$ modulo $4$. The same calculation as
\eqref{eq:noisyevent}, now for $D_\delta$, gives at $N\ge1$
\begin{equation}\label{eq:gapnoisyevent}
 \mu_N=\frac{1+\eta^N\cos(\pi N/2)-\delta A_N}{8}.
\end{equation}
For odd $N$, this event is negative exactly when $A_N>1/\delta$.
Since $A_N=\cosh(Na_\eta)/(\cosh a_\eta)^N$, convexity of
$\log\cosh$ gives, for $Na_\eta>c_\delta$,
\[
 \log A_N-\log(1/\delta)
 \ge N(a_\eta t_\delta-b_\eta)-c_\delta t_\delta.
\]
Choose the least odd integer strictly greater than
$c_\delta/(a_\eta-b_\eta/t_\delta)$. It is at most that number plus two
and makes the event strictly negative. This proves
\eqref{eq:noisysandwich}.

For $0<\eta,\delta\le1/2$, one has
$b_\eta\le a_\eta^2/2$, $a_\eta\le\operatorname{artanh}(1/2)$,
and $t_\delta\ge\sqrt3/2$. The denominator is positive, and
\[
 \frac{\eta}{a_\eta}
 <\frac{\eta N_*}{c_\delta}
 \le\frac{\eta}{a_\eta-(2/\sqrt3)b_\eta}
         +\frac{2\eta}{\operatorname{arcosh}2}.
\]
Both bounds tend to one, independently of $\delta$, proving
\eqref{eq:uniformsharp}. The same sandwich gives
$\eta N_*\to c_\delta$ for each fixed $0<\delta<1$.
Finally, $a_\eta\le4\eta/3$ and $c_\delta\ge\log(1/\delta)$ give
the lower bound in \eqref{eq:jointorder}. Choosing odd
$N>\log(2/\delta)/\log(1+\eta)$ gives its upper bound, since
$\log(1+\eta)\ge2\eta/3$ and
$\log(2/\delta)\le2\log(1/\delta)$ in the stated range.
\end{proof}

For $W_R$, the optimal weak-imaginary leading constant is consequently
\begin{equation}\label{eq:wrconstant}
 \lim_{\eta\downarrow0}\eta N_*(1/3,\eta)
 =\operatorname{arcosh}3=\log(3+\sqrt8)\simeq1.762747.
\end{equation}
Thus an inverse imaginary-strength cost and a logarithmic inverse-gap
cost are both necessary. The general upper bound has the correct joint
order for this two-history family. This does not assert that the residue
event realizes the first failure at every finite parameter value.

For three earlier noisy examples, the all-event condition
$\delta A_N\le m_N$ and the exact residue formula already restrict the
optimal onset to two consecutive depths:
\[
\begin{array}{c|ccc}
 \eta&1/100&1/10&1/2\\ \hline
 N_*(1/3,\eta)&177\text{ or }178&18\text{ or }19&4\text{ or }5
\end{array}
\]
These are exact finite ranges, not estimates obtained by rounding the
asymptotic formula.

\subsection{Pure partners near a real phase}
The manner of approaching the real boundary also matters. Consider
\[
 P_\theta=\frac12
 \begin{pmatrix}1&e^{-\ii\theta}\\e^{\ii\theta}&1\end{pmatrix},
 \qquad 0<\theta\le\pi/4.
\]
These PSD partners need not be normalized; positive normalization would
not change any event sign. The unblocked bound
\eqref{eq:resourcebound} costs $O(\theta^{-2}\log(nL/\Delta))$.
A restriction improves it. Let $k=\lceil\pi/(2\theta)\rceil$ and keep
only the histories $0^k,1^k$ of $P_\theta^{\otimes k}$. Its principal
block is $2^{1-k}P_\phi$, where $\phi=k\theta\in[\pi/2,3\pi/4]$.
For this block $\rho=1/2$. Setting $C=(8n+1)L/\Delta$, the strict
negativity condition in \eqref{eq:resourceaverage} therefore yields
the sufficient total depth
\begin{equation}\label{eq:purephasecost}
 N=k\bigl(\lfloor\log_2 C\rfloor+1\bigr)
 =O(\theta^{-1}\log(nL/\Delta)).
\end{equation}
The selectors have disjoint zero-one columns throughout.
Phase multiplication under tensor powers is already exploited by
Dowker--Wilkes in their self-composition argument; see Section 4.2,
especially Lemma 11 and its subsequent use \cite{dowker}. Here it bounds
copies of a fixed external partner while the tested matrix occurs once.

\begin{proposition}[Exact onset for a pure phase]\label{prop:pureonset}
For $W_R$ and $0<\theta\le\pi/4$, the earliest depth at which any event
of $W_R\otimes P_\theta^{\otimes N}$ has negative weight is exactly
\begin{equation}\label{eq:pureexact}
 N_*(\theta)=\left\lfloor\frac{2\pi}{3\theta}\right\rfloor+1.
\end{equation}
\end{proposition}
\begin{proof}
An event with slices $A_1,A_2$ gives amplitude sums
$z_j=\sum_{s\in A_j}e^{\ii\theta|s|}$. If $N\theta\le2\pi/3$,
each nonzero $z_j$ lies in the closed angular cone $[0,N\theta]$,
which has width less than $\pi$. Writing $r_j=|z_j|$, the event weight
therefore satisfies
\begin{align*}
 \mu&=\frac{2^{-N}}6
       (|z_1|^2+|z_2|^2+4\Re(\bar z_1z_2))\\
 &\ge\frac{2^{-N}}6
       \bigl[(r_1-r_2)^2+2(1+2\cos N\theta)r_1r_2\bigr]\ge0.
\end{align*}
Zero sums cause no difficulty. At the next integer depth,
$2\pi/3<N\theta\le11\pi/12<\pi$. The two singleton slices
$A_1=\{0^N\}$ and $A_2=\{1^N\}$ have weight
$2^{-N}(1+2\cos N\theta)/3<0$. This proves the exact onset.
\end{proof}

In particular, its optimal phase cost is $\Theta(\theta^{-1})$, so the
direct theorem's unblocked phase dependence need not be optimal.
Sharp constants for general partners, simultaneous optimal dependence
on dimension and gap, and the optimal phase cost for mixed partners
approaching a nonzero real off-diagonal entry remain open.

\section{A finite-composition bound on CHSH correlations}\label{sec:bell}
The implication from a strongly positive joint decoherence functional to
the Tsirelson bound is established \cite{craigbell}. The following gives a
finite-depth certificate using the fixed tester, before assuming strong
positivity.

\begin{proposition}[Finite-composition CHSH certificate]\label{prop:chsh}
Let $H=\{-1,1\}^4$ with coordinate functions $a_0,a_1,b_0,b_1$, and let
$D$ be Hermitian on $H$. For $x,y\in\{0,1\}$ and $u,v\in\{-1,1\}$,
write $e_{xy}^{uv}=\one_{\{a_x=u,b_y=v\}}$. Assume that each measured
pair partition has diagonal marginals
\begin{equation}\label{eq:bellmarginal}
 (e_{xy}^{uv})^*D e_{xy}^{u'v'}
 =\delta_{uu'}\delta_{vv'}P_{xy}(u,v),\qquad
 P_{xy}(u,v)\ge0,\quad\sum_{u,v}P_{xy}(u,v)=1.
\end{equation}
Set $C_{xy}=\sum_{u,v}uvP_{xy}(u,v)$ and
$S=C_{00}+C_{01}+C_{10}-C_{11}$.
For positive integers $p,q$, if $D\otimes Q^{\otimes r}$ is event-positive
at any depth
\begin{equation}
 r\ge\max\{4,3+\lceil\log_2(q+2p)\rceil\},
\end{equation}
then
\begin{equation}\label{eq:finitebell}
 |S|\le\frac qp+\frac{2p}{q}.
\end{equation}
Thus every $|S|>2\sqrt2$ has a finite fixed-partner composition certificate.
\end{proposition}
\begin{proof}
Regard the coordinate functions as real sign vectors. Equation
\eqref{eq:bellmarginal} gives $a_x^*Da_x=b_y^*Db_y=1$ and
$a_x^*Db_y=C_{xy}$. Put
$z_1=qa_0-p(b_0+b_1)$ and $z_2=qa_1-p(b_0-b_1)$. Direct expansion cancels
the unmeasured $b_0,b_1$ cross term and gives
\begin{equation}\label{eq:bellcertificate}
 z_1^*Dz_1+z_2^*Dz_2=2q^2+4p^2-2pqS.
\end{equation}
Their integer coordinates have magnitude at most $q+2p$. The encoding
lemma therefore realizes each quadratic form, multiplied by $2^{-r}$,
as a composite event weight. Nonnegativity yields the upper bound for
$S$; reversing both $a$ signs yields the bound for $-S$.
Taking $p/q\to1/\sqrt2$ proves the final assertion.
\end{proof}

For example, $(p,q)=(1,1),(2,3),(5,7),(12,17)$ give bounds
$3,17/6,99/35,577/204$ at sufficient depths $5,6,8,9$, respectively.
For Pell pairs $q^2-2p^2=\pm1$, the excess over $2\sqrt2$ is exactly
\begin{equation}
 \frac qp+\frac{2p}{q}-2\sqrt2
 =\frac{(q-\sqrt2p)^2}{pq}
 =\frac1{pq(q+\sqrt2p)^2}.
\end{equation}
No norm bound on $D$ is needed. The result retains the common joint
functional and measured-marginal premises in \eqref{eq:bellmarginal}; it
does not assert that the two exposing composite events are jointly
measurable outcomes. No new Tsirelson bound is claimed.

\section{Interpretation, scope, and reproducibility}
Within the finite-matrix setting, a non-real PSD partner, repeated tensor
composition, and the full event algebra suffice to enforce strong
positivity of every compatible Hermitian system. Theorem~\ref{thm:classification}
removes the exact-phase and purity requirements from the original
quadrature construction. It does not establish the availability of those
composites or events in an arbitrary physical theory.
Section~\ref{sec:quantum} supplies a quantum-history realization of one
tester; Section~\ref{sec:bell} states the separate measured-marginal
premises needed for its correlation application.

The real/non-real boundary depends on the specified event structure.
Strong positivity by itself does not select quantum dynamics, the Born
rule, relativity, or a theory of gravity. The result is a self-contained
statement about finite Hermitian matrices and their tensor products.

The standard-library script \texttt{verify\_fixed\_tester.py} uses exact
rational complex pairs to check residue counts, Gaussian-integer encoding,
event identities, both examples, a two-history census, depth lifts,
incidence transforms, finite-depth obstructions, and the quantum
coarse-graining and event lifts. Five additional standard-library
scripts check the partner classification's finite constructions,
the quantitative bounds, and the CHSH certificates. In particular, they
compare direct binary sums with the Fourier identity using exact
$\mathbb Q(e^{\pi\ii/4})$ arithmetic, verify the noisy event formula by
an independent recurrence, and check unbiased rounding and rational
countermodels. Two scripts independently evaluate the four-phase
expectation, construct deterministic events by conditional expectation,
check the real-part tensor spectrum, exhaust small all-event carriers,
and verify the noisy residue formula and exact onset ranges. Each script
writes its named result JSON; the accompanying read-first file specifies
all six replay commands. These are finite
checks; the proofs establish the unbounded statements. The code and results belong to the
same AI-assisted workflow, not independent peer review.

\subsection*{Contributions and AI collaboration}
Robert Barritz directed the research and its preparation for publication.
OpenAI's ChatGPT and Codex systems contributed substantially to mathematical
formulation, proof development and examination, examples, exact computational
verification, literature comparison, and manuscript preparation. Anthropic's
Claude contributed mathematical, computational, and literature review that
informed revisions. The AI contribution extended substantially beyond
language editing. AI-assisted review does not constitute human expert or
journal peer review.


\begingroup
\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{boes}
Paul Bo\"es and Miguel Navascu\'es,
\emph{Composing decoherence functionals},
Physical Review A \textbf{95}, 022114 (2017).
\href{https://doi.org/10.1103/PhysRevA.95.022114}{doi:10.1103/PhysRevA.95.022114}.
\href{https://arxiv.org/abs/1609.09723}{arXiv:1609.09723}.

\bibitem{dowker}
Fay Dowker and Henry Wilkes,
\emph{An argument for strong positivity of the decoherence functional in the
path integral approach to the foundations of quantum theory},
AVS Quantum Science \textbf{4}, 012601 (2022).
\href{https://doi.org/10.1116/5.0073587}{doi:10.1116/5.0073587}.
\href{https://arxiv.org/abs/2011.06120}{arXiv:2011.06120}.

\bibitem{historyhilbert}
Fay Dowker, Steven Johnston, and Rafael D. Sorkin,
\emph{Hilbert Spaces from Path Integrals},
Journal of Physics A: Mathematical and Theoretical \textbf{43},
275302 (2010).
\href{https://doi.org/10.1088/1751-8113/43/27/275302}{doi:10.1088/1751-8113/43/27/275302}.
\href{https://arxiv.org/abs/1002.0589}{arXiv:1002.0589}.

\bibitem{imaginarity}
Kang-Da Wu, Tulja Varun Kondra, Carlo Maria Scandolo, Swapan Rana,
Guo-Yong Xiang, Chuan-Feng Li, Guang-Can Guo, and Alexander Streltsov,
\emph{Resource theory of imaginarity in distributed scenarios},
Communications Physics \textbf{7}, 171 (2024).
\href{https://doi.org/10.1038/s42005-024-01649-y}{doi:10.1038/s42005-024-01649-y}.

\bibitem{craigbell}
David Craig, Fay Dowker, Joe Henson, Seth Major, David Rideout,
and Rafael D. Sorkin,
\emph{A Bell Inequality Analog in Quantum Measure Theory},
Journal of Physics A: Mathematical and Theoretical \textbf{40},
501--523 (2007).
\href{https://doi.org/10.1088/1751-8113/40/3/010}{doi:10.1088/1751-8113/40/3/010}.
\href{https://arxiv.org/abs/quant-ph/0605008}{arXiv:quant-ph/0605008}.
\bibitem{oqp36}
Open Quantum Problems, IQOQI Vienna,
\emph{Composition of decoherence functionals}, Problem 36.
\href{https://oqp.iqoqi.oeaw.ac.at/composition-of-decoherence-functionals}{Problem statement},
accessed September 14, 2026.
\end{thebibliography}
\endgroup
\end{document}